\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=1.08in,vmargin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{RGB}{27,65,101}
\definecolor{sea}{RGB}{0,101,93}
\definecolor{rust}{RGB}{162,67,26}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=ink,
 bookmarksnumbered,pdfauthor={Xuyang Peng},
 pdftitle={Topological unrecognizability of the four-sphere}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathcal D}
\newcommand{\normal}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\pres}[2]{\langle #1\mid #2\rangle}
\newcommand{\pih}{\pi_1}
\title{\vspace{-1.6em}Topological unrecognizability of the four-sphere}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
No algorithm decides whether a triangulated closed four-manifold is
homeomorphic to \(S^4\), even among PL integral homology four-spheres.
In the family we construct, every nontrivial
fundamental group contains the same finitely presented group with
unsolvable word problem. It follows by connected sum that every closed connected
PL four-manifold is topologically unrecognizable.

We perform six circle surgeries on a fixed connected sum of products
\(S^1\times Y_i\), with \(Y_i\) homology three-spheres. Each surgery
eliminates a circle generator and forces a prescribed word to centralize
an entire three-manifold group. We choose inner automorphisms of coprime
periods so that a single product of commutators enforces a graph of
commutations. To realize an undecidable problem on this graph we construct
a two-generator group with two prescribed commutator relators and one
further relation. The last relation identifies copies of a subgroup
with undecidable membership while forcing the direct products in which
the subgroup lies.
\end{abstract}

\section{Introduction}

Suppose a finite triangulation is known to describe a closed four-manifold
with the integral homology of the sphere. To recognize \(S^4\) up to
homeomorphism, exactly one question remains. Is the fundamental group
trivial? Indeed, simple connectivity gives a homotopy sphere, and
Freedman's theorem then gives a topological sphere. We prove that this
last question is undecidable.

\begin{theorem}\label{thm:main}
No algorithm decides homeomorphism to \(S^4\) among finite PL
triangulations of closed connected orientable four-manifolds with the
integral homology of \(S^4\).
\end{theorem}

This answers Problem~4.53 of the K3 problem list
\cite[pp.~232--233]{K3} and Question~1.4 of Bastl et al.\ \cite{Algorithms}. The input is a finite abstract
simplicial complex promised to triangulate such a manifold. We ask for
a topological homeomorphism. Recognition up to PL homeomorphism or
diffeomorphism is a separate question.

\begin{theorem}\label{thm:family}
There are fixed finitely presented groups \(Q_0\) and \(K\), both with
unsolvable word problem, and an algorithm taking a word \(w\) in the
generators of \(Q_0\) to a triangulated PL integral homology four-sphere
\(M_w\) such that
\[
\begin{aligned}
w=1\text{ in }Q_0 &\quad\Longrightarrow\quad M_w\cong_{\rm TOP} S^4,\\
w\ne1\text{ in }Q_0 &\quad\Longrightarrow\quad K\hookrightarrow\pih(M_w).
\end{aligned}
\]
\end{theorem}

In particular every fundamental group in the second case has unsolvable
word problem, by restriction to the fixed finitely generated subgroup.
Connected sum carries the obstruction to every closed connected PL
target in dimension four.

\begin{cor}\label{cor:all}
For every fixed closed connected PL four-manifold \(D\), deciding
homeomorphism to \(D\) among closed connected PL four-manifolds is
undecidable. The input may be required to have the integral homology
of \(D\).
\end{cor}

\begin{proof}
Take a triangulation of \(D\) and form \(D\# M_w\) effectively by deleting
open PL balls in the interiors of top-dimensional simplices and
identifying their boundaries simplicially after subdivision. The punctured
\(M_w\) is a homology ball, by excision and the fundamental class.
Map this homology ball
to the missing ball of \(D\) by contracting the boundary identification
radially on a collar and sending the rest to the center. Together with
the identity on the punctured \(D\), this gives a homology equivalence
\(D\#M_w\to D\) by Mayer--Vietoris.

If \(M_w\) is homeomorphic to \(S^4\), the punctured summand is a
topological ball by the generalized Schoenflies theorem
\cite[Theorem~5]{Brown}, since the gluing sphere is bicollared. The
boundary identification extends over a ball. Otherwise van Kampen gives
\(\pih(D)*\pih(M_w)\), whose minimum number of generators is strictly
larger than that of \(\pih(D)\) by Grushko's theorem \cite{Grushko}.
Thus a recognizer for \(D\) would decide the word problem of \(Q_0\).
\end{proof}

\subsection{Where the second homology comes from}

Markov \cite[Theorem~1]{Markov} proved that in each dimension
at least four some fixed manifold is unrecognizable. The challenge
in prescribing the target is to control the manifold obtained when
the presented group is trivial. Write \(D_k=\#^k(S^2\times S^2)\), with \(D_0=S^4\).
Gordon \cite{Gordon} obtained topological unrecognizability for \(D_{12}\).
Tancer \cite{Tancer} related the number of summands to the excess of
relators over generators and obtained \(D_9\)
(see also the correction to the group construction in \cite[Section~1]{KLR}).
Kegel, Li and Ren
\cite{KLR} obtained \(D_7\) topologically and \(D_9\) smoothly, and
Gordon \cite{GordonPL} obtained \(D_7\) in the PL category.
Ren \cite{Ren} constructed a two-generator four-relator family with
undecidable triviality problem, obtaining topological and smooth
unrecognizability for all \(D_k\) with \(k\ge 2\).

To see the role of the excess, start with \(\#^g(S^1\times S^3)\) and do surgery on \(r\) circles
representing the relators of a presentation on \(g\) generators. Each
surgery adds two to the Euler characteristic, giving \(\chi=2-2g+2r\).
When the group is trivial the second Betti number is therefore
\(2(r-g)\). Reaching the sphere by this calculation would require
a balanced presentation on every input. The existence of a balanced
family with undecidable triviality is a long-standing question \cite[Section~1]{KLR}.

We change the starting manifold, keeping the same Euler characteristic.
Replace each \(S^3\) by an integral homology three-sphere \(Y_i\) with
fundamental group \(H_i\). The corresponding free factor is now
\(\langle y_i\rangle\times H_i\). Surgery along \(y_i B_i^{-1}\), for
a word \(B_i\) in the three-manifold groups, makes the substitution
\[
  y_i=B_i,\qquad [y_i,H_i]=1\quad\Longrightarrow\quad [B_i,H_i]=1 .
\]
Thus one surgery per summand suffices to impose a whole family of
relations while returning to \(\chi=2\). The \(H_i\) are perfect, so
the resulting manifold is always a homology sphere. The problem is to
make these particular relations express an undecidable computation.

\subsection{The two constructions}

\paragraph{From centralizers to a graph.}
Sections~\ref{sec:surgery}--\ref{sec:packing} give a general construction
for a graph with one generator \(h_i\) and one word \(R_i\) at each
vertex. Define \(K\) by imposing just the relations
\[
   [h_i,h_j]=1\quad(ij\text{ an edge}),\qquad [h_i,R_i]=1 .
\]
We use one summand per vertex and one extra summand. A distinguished
element \(t\) of the extra group acts on each \(H_i\) by conjugation by
\(h_i\). Coprime periods let us vary these actions independently.
We arrange that \(t\) fixes a product of commutators. Comparing it with
its transforms forces every graph relation. In the reverse direction,
we attach the three-manifold groups to \(K\times\Z\) by amalgamation. A different integer character certifies each attachment.

\paragraph{From a path to subgroup membership.}
Section~\ref{sec:graph} reduces the task for a five-vertex path to
finding an undecidable word problem with a specific presentation
\[
   B=\pres{b,s}{[s,A],\ [b,T^N],\ R},\qquad T=[b,s],\quad A=bT^{-1}.
\]
The placement of \(s\) and \(b\) in the first two commutators makes
them usable at two vertices of the path. To construct \(R\), we adapt
Ren's translation and doubling action and change of generators
\cite{Ren}. Ren uses the action to place many relators in commuting
factors and recover a group through a central extension. Here the
action moves pairs of words in a construction of Mihailova type
\cite{Mih}. Their orbit generates a subgroup \(Z\) with undecidable
membership. In Sections~\ref{sec:orbit} and~\ref{sec:slices} we arrange
that \(R\) forces both the commutations defining the ambient product
and the identification of five copies of \(Z\). A word belongs to
\(Z\) precisely when its copies in two different factors agree.

\paragraph{Reading the reduction.}
Starting from the word problem for \(Q_0\), we obtain the equivalences
\[
\begin{array}{ccccc}
w=1\text{ in }Q_0
&\overset{\S\ref{sec:orbit}}{\iff}& u(w)\in Z
&\overset{\S\ref{sec:slices}}{\iff}& U(w)=1\text{ in }B \\[2pt]
&&&&\Updownarrow\ {\scriptstyle\S\ref{sec:graph}}\\[2pt]
M_w\cong_{\rm TOP} S^4
&\overset{\S\ref{sec:end}}{\iff}& G(V(w))=1
&\overset{\S\ref{sec:packing}}{\iff}& V(w)=1\text{ in }K .
\end{array}
\]
Here \(U(w)\) compares two copies of \(u(w)\), and \(V(w)=[e,U(w)]\)
uses the middle vertex \(e\) of the path. The construction ensures that
whenever \(V(w)\ne 1\), it has infinite order. This allows the final
three-manifold group to be attached along \(\Z^2\).

\paragraph{Conventions.}
We write \(x^y=y^{-1}xy\), \([x,y]=x^{-1}y^{-1}xy\), and
\(\normal{S}_G\) for normal closure in \(G\). A relation \([B,H]=1\)
means that \(B\) commutes with every element of \(H\). In quotients,
subgroup names denote images unless injectivity is specified.
We use the normal form theorem for \(A*_C B\) with injective edge
maps. Both factors embed, they intersect in \(C\), and a nonempty
alternating product of elements of the factors outside \(C\) is
nontrivial. All homology has integral coefficients.

\begingroup
\small
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0pt}{1.6em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{One circle surgery per summand}\label{sec:surgery}

Let \(Y_0,\ldots,Y_n\) be fixed smooth oriented integral homology
three-spheres. Put \(H_i=\pih(Y_i)\), with finite presentations fixed,
and \(F=H_0*\cdots*H_n\). To a tuple of words \(B_0,\ldots,B_n\)
in \(F\) associate the quotient
\begin{equation}\label{eq:centralizers}
  G=F/\normal{[B_i,H_i]\ (0\le i\le n)}_F.
\end{equation}
This presentation is finite since it suffices to commute \(B_i\)
with a generating set of \(H_i\).

\begin{prop}\label{prop:realization}
The group \(G\) is the fundamental group of a smooth integral homology
four-sphere obtained by \(n+1\) circle surgeries on
\[
              X=\mathop{\#}_{i=0}^n(S^1\times Y_i).
\]
Given the words \(B_i\), one can compute a finite PL triangulation of
an integral homology four-sphere with fundamental group isomorphic to \(G\).
\end{prop}

\begin{proof}
The group of \(X\) is the free product of the
\(\langle y_i\rangle\times H_i\), with \(y_i\) the circle generators.
Choose disjoint embedded circles representing the free homotopy
classes of \(y_i B_i^{-1}\). This is possible by smooth general
position since \(1+1<4\). The oriented normal three-plane bundles are
trivial since \(\mathrm{SO}(3)\) is connected. Choose any framings
and replace each \(S^1\times D^3\) by \(D^2\times S^2\) via the
framed boundary identification, with orientations chosen compatibly.

Paths, loops and homotopies of loops can all be moved off the cores,
relative to boundary data already disjoint from them, since \(2+1<4\).
The core complement deformation retracts onto the exterior of the
open tubes. Thus the exterior is connected and has the original
fundamental group. Van Kampen kills the image of the circle generator
of each boundary \(S^1\times S^2\), exactly the indicated word up to
conjugacy and inversion. As no \(B_i\) involves any \(y_j\), we may
eliminate all \(y_i\) simultaneously, leaving \eqref{eq:centralizers}.

Each product has Euler characteristic zero. Each connected sum subtracts
two, and each surgery adds two because the common boundary and the
removed tube have Euler characteristic zero. The resulting closed
connected oriented manifold has
\[
                       \chi=-2n+2(n+1)=2.
\]
The group \(G\) is perfect since all the \(H_i\) are perfect.
For any closed connected oriented four-manifold \(M\) with this group
and Euler characteristic, \(H_1(M)=0\), and duality gives
\(H_3(M)\cong H^1(M)=0\). Moreover,
\[
       H_2(M)\cong H^2(M)\cong\operatorname{Hom}(H_2(M),\Z),
\]
where the universal coefficient theorem uses \(H_1(M)=0\).
Hence \(H_2(M)\) is free abelian and its rank is \(\chi(M)-2=0\).

\smallskip
\noindent\emph{Effective output.}
Only the group and Euler characteristic entered the last paragraph.
This lets us pass directly from existence to an algorithm. Enumerate
finite certificates with the following data.
\begin{enumerate}
\item A finite connected pure four-dimensional simplicial complex of
Euler characteristic two, with coherent orientations of its facets.
For every vertex, include a sequence of stellar subdivisions, inverse
stellar subdivisions and simplicial isomorphisms from the boundary of
a four-simplex to its link.
\item For the presentation of the fundamental group read from the
two-skeleton by collapsing a maximal tree, and the presentation
\eqref{eq:centralizers}, give words specifying maps on generators in
both directions. Supply proofs that each relator maps to the identity
and each composite fixes each generator. A proof of a word equality
\(x=y\) expresses \(xy^{-1}\) as a product of conjugates of
defining relators and their inverses, checked by free reduction.
\end{enumerate}
All these tests are finite. The stellar equivalence theorem
\cite[Theorem~4.5]{Lickorish} makes the link certificates necessary
and sufficient for PL three-sphere links. Such links certify a closed
PL four-manifold. The second part certifies precisely an isomorphism
of groups.

Enumerate by total encoding length and return the first successful
complex. The smooth surgery manifold admits a compatible finite PL
triangulation by the smooth triangulation theorem. For it the required
isomorphism exists, and every true equality in the two presentations
has a finite proof of the indicated form. Thus the search terminates.
Every possible output satisfies the homology calculation above.
\end{proof}

\section{Homology spheres with periodic inner automorphisms}\label{sec:blocks}

For amalgamation we need an element \(h\) of infinite order in
\(H=\pih(Y)\). To separate relations we want conjugation by \(h\) to
have finite order. We will also need the differences between a second
generator \(k\) and its conjugates by powers of \(h\) to generate \(H\).

\begin{lemma}\label{lem:block}
For every prime \(q\ge7\) there is a smooth oriented integral homology
three-sphere \(Y(q)\) with \(H(q)=\pih(Y(q))=\langle h,k\rangle\)
such that \(h\) has infinite order, \(h^q\) is central, and
\begin{equation}\label{eq:diff}
     H(q)=\big\langle k^{h^a} k^{-1}:a\in\Z\big\rangle .
\end{equation}
In particular every image in which \(h\) is central is trivial.
\end{lemma}

\begin{proof}
Choose \(\epsilon\in\{1,-1\}\) congruent to \(q\) modulo \(6\) and
put \(\gamma=(\epsilon-q)/6\). Start with the product of a pair of
pants and a circle. Use based boundary loops \(k,l,h\) of the pants
with \(klh=1\), and write \(f\) for the circle. Fill the boundary tori
along
\[
                 k^2 f^{-1},\qquad l^3 f,\qquad h^q f^{-\gamma}.
\]
These are primitive slopes since \(q+6\gamma=\epsilon\). The filled
manifold \(Y(q)\) has group
\[
 H(q)=\pres{k,l,h,f}{f\text{ central},\
      k^2=f,\ l^3=f^{-1},\ h^q=f^\gamma,\ klh=1}.
\]
The last relation and \(f=k^2\) leave \(k,h\) as generators.
The abelianization matrix, with columns \(k,l,h,f\), is
\begin{equation}\label{eq:matrix}
     E=\begin{pmatrix}
       2&0&0&-1\\
       0&3&0&1\\
       0&0&q&-\gamma\\
       1&1&1&0
     \end{pmatrix},\qquad
     \det E=3q-2q+6\gamma=\epsilon .
\end{equation}
Thus \(H(q)\) is perfect and \(Y(q)\) is a homology sphere by duality.

\smallskip
\noindent\emph{Generation by differences.}
Write \(k_a=k^{h^a}\), \(d_a=k_a k^{-1}\). Then
\[
     d_a^{h^{\pm1}}=d_{a\pm1}d_{\pm1}^{-1},\qquad
     d_a^k=k^{-1}k_a=k k_a^{-1}=d_a^{-1},
\]
the middle equality using \(k_a^2=k^2=f\). Thus the subgroup generated
by the \(d_a\) is normal. In its quotient \(h\) and \(k\) commute,
so perfectness gives \eqref{eq:diff}. The same generating identity
holds in every image.

\smallskip
\noindent\emph{Infinite order.}
We give a direct verification so that the role of the central fiber
in the later embeddings is explicit. Choose \(\rho>1\) with
\(\sqrt3(\rho+\rho^{-1})/2=2\cos(\pi/q)\), possible since \(q>6\).
In \(\mathrm{PSL}_2(\mathbb R)\) take the classes of
\[
    K_1=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
    L_1=\begin{pmatrix}1/2&-\rho\sqrt3/2\\
             \sqrt3/(2\rho)&1/2\end{pmatrix},\qquad
    H_1=(K_1L_1)^{-1}.
\]
Their traces in the displayed lifts are \(0,1,-2\cos(\pi/q)\).
The eigenvalue ratios have orders \(2,3,q\), respectively, giving
these projective orders.

Identify the oriented projective line with \(\mathbb R/\Z\).
Choose increasing lifts \(K',L',H'\) of the three actions to
\(\mathbb R\). They commute with \(F(x)=x+1\), and for some integers
\(u,v,r,s\),
\[
  (K')^2=F^u,\qquad (L')^3=F^v,\qquad (H')^q=F^r,\qquad
  K'L'H'=F^s .
\]
Here \(u\) is odd. Otherwise \(K'F^{-u/2}\) would be an increasing
involution of the line with nonidentity projection, impossible since
an increasing map moving a point moves it farther in the same direction
on the second iterate.

Send \(k,l,h,f\) respectively to
\(K'F^a,L'F^b,H'F^c,F^d\). The four remaining relations become
\[
              E(a,b,c,d)^{\mathsf T}=-(u,v,r,s)^{\mathsf T}.
\]
By \eqref{eq:matrix} there is an integral solution. Its first equation
gives \(d=2a+u\), which is odd. Thus \(f\) has infinite order and
so does \(h\), since \(h^q=f^\gamma\) and \(\gamma\ne0\).
\end{proof}

\section{Encoding a graph by centralizers}\label{sec:packing}

Let \(\Gamma\) be a finite simple graph on \(1,\ldots,n\). Choose words
\(R_i\) in \(h_1,\ldots,h_n\) and define
\begin{equation}\label{eq:tests}
 K=\big\langle h_1,\ldots,h_n\ \big|\
   [h_i,h_j]\ (ij\in E(\Gamma)),\quad [h_i,R_i]\ (1\le i\le n)
   \big\rangle .
\end{equation}
All relators are commutators, so there are characters
\(\lambda_i:K\to\Z\) given by \(\lambda_i(h_j)=\delta_{ij}\).
We assume \(\lambda_i(R_i)=0\). This normalization is always available
by multiplying \(R_i\) on the left by a power of \(h_i\).

\begin{theorem}\label{thm:transfer}
Given a word \(V\) on the generators of \eqref{eq:tests}, one can
compute a presentation \(G(V)\) of the form \eqref{eq:centralizers}
on \(n+1\) fixed three-manifold groups and a homomorphism
\(\eta:K\to G(V)\) with the following properties.
\begin{enumerate}
\item If \(V=1\) in \(K\), then \(G(V)=1\).
\item If \(V\) has infinite order in \(K\), then \(\eta\) is injective.
\end{enumerate}
\end{theorem}

\subsection{The words for surgery}

Take distinct primes \(q_0,\ldots,q_n\ge7\) and write
\(H_i=H(q_i)\) with the generators \(h_i,k_i\) of
Lemma~\ref{lem:block}. Put \(t=h_0\). We evaluate words on the
vertices using the distinguished \(h_i\) for \(i>0\).
Orient each edge towards its larger endpoint and form the words
\begin{equation}\label{eq:pack}
   L_i=\left(\prod_{\substack{j>i\\ ij\in E(\Gamma)}}k_j\right)R_i,
       \qquad P=\prod_{i=1}^n [k_i,L_i] ,
\end{equation}
with both products in increasing order. The \(n+1\) words in
\eqref{eq:centralizers} are
\begin{equation}\label{eq:bi}
        B_i=t h_i^{-1}\quad(1\le i\le n),\qquad B_0=VPt^{-1}.
\end{equation}
Only \(B_0\) depends on the input. We will first extract all the
commutations from the fact that \(t\) centralizes \(P\), and then
use the full condition on \(H_0\) to distinguish the two cases of
the theorem.

\subsection{Separating the commutations}

\begin{lemma}\label{lem:extract}
In \(G(V)\) one has
\[
    [H_i,H_j]=1\quad(ij\in E(\Gamma)),\qquad
    [H_i,R_i]=1\quad(1\le i\le n),\qquad P=1 .
\]
\end{lemma}

\begin{proof}
For \(i>0\) and \(x\in H_i\), the condition \([t h_i^{-1},H_i]=1\)
gives \(x^t=x^{h_i}\). In particular \(t\) fixes each \(h_i\) by
conjugation and hence fixes \(V\) and all \(R_i\). Since \(t\in H_0\),
the relation \([VPt^{-1},t]=1\) gives \(P^t=P\).

Fix \(i>0\) and \(a\in\Z\). Choose \(m\) by the Chinese remainder
theorem with
\[
 m\equiv a\pmod{q_i},\qquad
 m\equiv0\pmod{q_j}\quad(1\le j\le n,\ j\ne i).
\]
Conjugation by \(t^m\), denoted \(\alpha_{i,a}\), acts on \(H_i\)
by \(h_i^a\) and fixes every other positive-index group pointwise.
Indeed \(t\) normalizes each \(H_j\) and \(h_j^{q_j}\) is central in
it. We make no prescription on \(H_0\). This operation fixes \(P\)
and every word in the \(h_j\).

\smallskip
\noindent\emph{First separation, within \(P\).}
Proceed in increasing order of \(i\), with \([k_r,L_r]=1\) already
proved for \(r<i\). In
\[
       P=[k_i,L_i]\,[k_{i+1},L_{i+1}]\cdots[k_n,L_n]
\]
only the displayed \(k_i\) can change under \(\alpha_{i,a}\).
This is the reason for orienting the edges. Cancellation of the
unchanged suffix gives
\[
       [k_i^{h_i^a},L_i]=[k_i,L_i].
\]
For any \(x,y,L\), the equality \(x^{-1}x^L=y^{-1}y^L\) gives
\((xy^{-1})^L=xy^{-1}\). Hence \(L_i\) commutes with all
\(k_i^{h_i^a}k_i^{-1}\), and \eqref{eq:diff} gives
\([H_i,L_i]=1\). In particular \([k_i,L_i]=1\), as needed for the
next step. This proves \(P=1\).

\smallskip
\noindent\emph{Second separation, within \(L_i\).}
Suppose the current word centralizing \(H_i\) is \(k_j D\), with \(j\)
the first remaining later neighbor of \(i\). The suffix \(D\) is fixed
by \(\alpha_{j,a}\), even if \(R_i\) contains \(h_j\).
The same operation fixes \(H_i\) pointwise, so \(k_j^{h_j^a}D\)
also centralizes \(H_i\). In the centralizer we may form
\[
      (k_j^{h_j^a}D)(k_j D)^{-1}=k_j^{h_j^a}k_j^{-1}.
\]
By \eqref{eq:diff}, \(H_j\) centralizes \(H_i\). We may delete \(k_j\)
on the left and repeat with \(D\). When all such letters have been
removed the remaining word is \(R_i\), proving the claim.
\end{proof}

It follows that the assignment of the vertices to the distinguished
elements defines \(\eta:K\to G(V)\). If \(V=1\) in \(K\), then
\(B_0=t^{-1}\) in \(G(V)\). Thus \(t\) is central in the image of
\(H_0\), which is trivial by Lemma~\ref{lem:block}. With \(t=1\),
each \(h_i\) in turn is central in the image of \(H_i\). All factors
are trivial. This proves the first assertion of Theorem~\ref{thm:transfer}.

\subsection{Preserving the group on the vertices}\label{sec:survive}

Assume \(V\) has infinite order in \(K\). We construct a group \(E\)
and maps
\begin{equation}\label{eq:diagram}
                 K\xrightarrow{\ \eta\ }G(V)\xrightarrow{\ \psi\ } E
\end{equation}
whose composite is an embedding. The point is to impose commutations
with entire \(H_i\)'s while retaining all previous groups at every step.

Start with \(E_0=K\times\langle t\rangle\), with \(t\) infinite cyclic.
At stage \(i\) we attach \(H_i\) to \(E_{i-1}\) along its distinguished
\(h_i\), which is already present as a vertex generator. The subgroup
of \(E_{i-1}\) that must commute with the new factor is
\begin{equation}\label{eq:Ci}
 C_i=\big\langle t h_i^{-1},\ R_i,\
        H_j\ (j<i,\ ij\in E(\Gamma)),\
        h_j\ (j>i,\ ij\in E(\Gamma))\big\rangle .
\end{equation}
For a later neighbor only the vertex generator is available. Requiring
it to commute now ensures that the entire earlier group can be included
when that neighbor is attached.

\begin{lemma}\label{lem:attachment}
At each stage the subgroup \(\langle h_i,C_i\rangle\) of \(E_{i-1}\)
is the internal direct product \(\langle h_i\rangle\times C_i\),
with \(h_i\) of infinite order. Consequently the groups
\begin{equation}\label{eq:attach}
 E_i= E_{i-1}*_{\langle h_i\rangle\times C_i}(H_i\times C_i)
\end{equation}
are defined with injective edge maps, identifying the two copies of
\(C_i\) and the two distinguished elements \(h_i\).
\end{lemma}

\begin{proof}
The following induction keeps track of precisely the characters that
are still needed. On \(E_0\) define, for \(1\le r\le n\),
\[
             \mu_r(x t^a)=\lambda_r(x)+a .
\]
Before stage \(i\), assume that every \(\mu_r\) for \(r\ge i\) has
extended to \(E_{i-1}\), vanishing on all earlier \(H_j\). Assume also
that the earlier amalgamations embed their factors. Both assertions
hold initially.

The element \(h_i\) commutes with the first two generators of
\eqref{eq:Ci} and with the later vertex generators by the direct product
and \eqref{eq:tests}. For an earlier neighbor \(j\), we had \(h_i\in C_j\),
so \(H_j\) commutes with \(h_i\) by the direct product in
\eqref{eq:attach} at stage \(j\). This proves commutation.
For the intersection, the relevant values are
\[
\begin{array}{c|ccccc}
 & h_i & t h_i^{-1} & R_i & H_j\ (j<i) & h_j\ (j>i)\\ \hline
 \mu_i &1&1-1&\lambda_i(R_i)=0&0&0 .
\end{array}
\]
Thus \(h_i\) has infinite order and \(\langle h_i\rangle\cap C_i=1\).
This proves the internal product assertion. On the other side of the
amalgam the distinguished element has infinite order by
Lemma~\ref{lem:block}. The normal form theorem now gives the embeddings.

For every \(r>i\), use on \(H_i\times C_i\) the map
\((x,c)\mapsto\mu_r(c)\). The restrictions on the common subgroup agree
because \(\mu_r(h_i)=0\). Hence \(\mu_r\) extends and kills \(H_i\).
This completes the induction. The character \(\mu_i\) itself is used
for the last time just before attaching the perfect group \(H_i\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:transfer}]
In \(E_n\) the positive-index factors centralize their respective
\(t h_i^{-1}\) and \(R_i\), and adjacent factors commute. In particular
\(P=1\). Put \(D=Vt^{-1}\). The last attachment uses
\[
          \langle t,D\rangle=\langle t\rangle\times\langle D\rangle
                        \cong\Z^2 .
\]
Indeed \(t^aD^b=V^bt^{a-b}\) lies in the embedded \(E_0\) and is trivial
only for \(a=b=0\). This is where infinite order of \(V\) is used.
Set
\[
       E=E_n*_{\langle t\rangle\times\langle D\rangle}
                      (H_0\times\langle D\rangle),
\]
identifying \(t\) with \(h_0\). Again the factors embed. Since \(B_0=D\)
in this group, all conditions \eqref{eq:bi} hold. The inclusions of
the \(H_i\) therefore define \(\psi\) in \eqref{eq:diagram}. On each vertex the composite
sends \(h_i\) to the original \(h_i\in K\le E_0\le E\). Thus it is the
inclusion of \(K\), proving injectivity of \(\eta\).
\end{proof}

\section{A path on five vertices}\label{sec:graph}

To apply Theorem~\ref{thm:transfer}, we need a computable family of
words in a single group \(K\) of the form \eqref{eq:tests}. Every word
must be trivial or of infinite order, and distinguishing the two cases
must be undecidable. We start with a result about three-relator groups.

\begin{prop}\label{prop:three}
There exist a finitely presented group \(Q_0\) with unsolvable word
problem, an integer \(N>0\), a word \(R\) in the commutator subgroup of
\(F(b,s)\), and a computable
map \(w\mapsto U(w)\) from words for \(Q_0\) to words on \(b,s\)
such that, writing
\begin{equation}\label{eq:B}
 \begin{aligned}
 T&=[b,s],\qquad A=bT^{-1},\\
 B_*&=\pres{b,s}{[s,A],\ [b,T^N]},\qquad
 B=B_*/\normal{R}_{B_*},
 \end{aligned}
\end{equation}
one has \(U(w)=1\) in \(B\) if and only if \(w=1\) in \(Q_0\).
\end{prop}

Ren's two-generator three-relator universal group
\cite[Section~7]{Ren} has infinite cyclic abelianization. Here
\(B\) has abelianization \(\Z^2\), since all three relators have zero
exponent sums. The two specified commutators let us realize the
relations of \(B_*\) on a path while reserving the middle vertex for \(R\).

Number the vertices in the order \((h_1,h_2,h_3,h_4,h_5)=(b,s,c,d,e)\), and use
the path in Figure~\ref{fig:path}. Thus \(c,d\) are a second pair
of letters next to \(b,s\), respectively, and \(e\) is adjacent to
both \(c,d\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.28cm,y=1cm]
\draw[ink,thick] (0,0)--(4,0);
\foreach \x/\letter/\index/\word in {0/b/1/{ds^{-1}},1/c/3/{T^N},2/e/5/{R},3/d/4/{A},4/s/2/{cb^{-1}}}{
\node[circle,draw=ink,fill=white,thick,minimum size=7.2mm] at (\x,0) {\(\letter\)};
\node[sea] at (\x,-.75) {\(\word\)};
\node[ink,font=\small] at (\x,.67) {\(h_{\index}\)};
}
\end{tikzpicture}
\caption{An edge means that its endpoints commute. Each vertex also
commutes with the word below it. The indices above the path give the
order used in \eqref{eq:pack}.}\label{fig:path}
\end{figure}

Explicitly the presentation is
\begin{equation}\label{eq:path}
 K=\left\langle b,s,c,d,e\ \middle|\
 \begin{array}{c}
 [b,c],\ [s,d],\ [c,e],\ [d,e],\\
 {}[b,ds^{-1}],\ [s,cb^{-1}],\ [c,T^N],\ [d,A],\ [e,R]
 \end{array}\right\rangle .
\end{equation}
Each word below a vertex has zero exponent sum in that vertex.

\begin{lemma}\label{lem:path}
For every word \(U\) on \(b,s\), the element \([e,U]\) of \(K\)
is trivial if \(U=1\) in \(B\), and has infinite order otherwise.
\end{lemma}

\begin{proof}
The relations imply that \(cb^{-1}\) and \(ds^{-1}\) each commute
with \(b,s\). Thus on \(\langle b,s\rangle\) conjugation by \(c,d\)
agrees with conjugation by \(b,s\), respectively. In particular
\([c,T^N]\) and \([d,A]\) impose the two defining relations of \(B_*\).
The letter \(e\) commutes with \(R\) and with \(c,d\), so it commutes
with \(R^{g(b,s)}=R^{g(c,d)}\) for every word \(g\). This proves the
trivial case, since \(U\) then belongs to \(\normal{R}_{B_*}\).

For the converse we need the exact subgroup centralized in a model.
Take
\[
       J=B_*\times F(\widehat c,\widehat d),\quad
       c=(b,\widehat c),\quad d=(s,\widehat d),\quad
       S=\langle c,d,(R,1)\rangle\le J ,
\]
where \(F(\widehat c,\widehat d)\) is free and \(b,s\) are identified
with their first-factor copies. We claim
\begin{equation}\label{eq:intersect}
       S\cap(B_*\times1)=\normal{R}_{B_*}\times1 .
\end{equation}
Conjugating by words in \(c,d\) gives the inclusion from right to left.
In the other direction, delete the letters \((R,1)^{\pm1}\) from a
word in \(S\) with trivial second projection. The remaining word
on \(c,d\) freely reduces to the empty word, as seen in the second
factor. Its first projection agrees in \(B\) with that of the original
word, proving \eqref{eq:intersect}.

Now form \(J*_S(S\times\langle e\rangle)\), with \(e\) infinite cyclic.
All relations of \eqref{eq:path} hold there. If \(U\ne1\) in \(B\),
then \(U\notin S\) by \eqref{eq:intersect}. For every positive integer
\(a\), the word
\[
                        (e^{-1}U^{-1}eU)^a
\]
alternates between the two factors with every syllable outside \(S\).
It is nontrivial by normal form. This gives infinite order already in
\(K\).
\end{proof}

It remains to prove Proposition~\ref{prop:three}. The two fixed
commutators in \(B_*\) will let us translate and double a cyclic
index. We will use the last relator to make different parts of that
index set agree on a subgroup. The next section constructs the subgroup
before introducing the presentation that realizes it.

\section{An affine orbit with undecidable membership}\label{sec:orbit}

The starting point is the diagonal construction of Mihailova
\cite{Mih}. We need an additional constraint. The generators of the
subgroup must be all the translates of \emph{one} element under a
specified affine action. Two difficulties arise. A translate might
bring together unrelated entries of the element, and a product
realizing the desired pair might have unwanted entries elsewhere.
We address the first by recording a direction in a free group and
the second by reserving one pair of positions for a commutator.

\subsection{The pairs and their positions}

Fix a presentation \(Q_0=\pres{X_0}{\D}\) with unsolvable word problem
such that
\[
                 |X_0|\le7,\qquad |X_0|+|\D|\le21 .
\]
For instance take Borisov's construction \cite{Borisov} in the form
\(\Gamma_4\) of \cite[Section~2, (1) and Theorem~2.1]{KLR}. There
are seven generators, and the four successive blocks contribute
\(4,4,2,3\) relations. The three-generator nine-relator group of
\cite[Theorem~1.1]{KLR} also suffices.

Adjoin a fresh letter \(z\), let \(X=X_0\sqcup\{z\}\) and set
\(Q=Q_0*\langle z\rangle\), with \(z\) infinite cyclic. In the
direct product \(F(X)\times F(X)\) of two free groups take the list
\begin{equation}\label{eq:pairs}
   (x,x)\quad(x\in X_0),\qquad (r,1)\quad(r\in\D).
\end{equation}
Every pair has equal images in \(Q\). If \(w=1\) in \(Q_0\),
then \((w,1)\) belongs to the subgroup generated by this list.
Indeed, express \(w\) as a product of conjugates of relators and their
inverses in \(F(X_0)\), and use the diagonal for the conjugations.
We will use \((z,z)\) separately. Taking a commutator with it turns
\((w,1)\) into \(([w,z],1)\), and the free product normal form gives
\begin{equation}\label{eq:z}
             [w,z]=1\text{ in }Q\quad\Longleftrightarrow\quad
                     w=1\text{ in }Q_0 .
\end{equation}

Put \(p=179\). In \(\F_p\) assign the pairs \eqref{eq:pairs}, in any
fixed order, to consecutive disjoint ordered pairs of positions
\[
            (44,45),\ (46,47),\ \ldots,\ (84,85)
\]
using only as many as needed. Assign \((z,z)\) to \((0,1)\).
Write \(S\) for the set of used positions, \(v_r\) for the word at
\(r\), and \(\pi(r)\) for its partner. In particular
\(\pi(r)-r\) is \(1\) or \(-1\). Intervals of integers below are
viewed in \(\F_p\).

\subsection{Recording the partner of a position}

Let \(I=\Z/p^2\Z\), and write \(\bar r\in I\) for the lift of a
residue by its representative in \([0,p-1]\). For \(d\in\F_p\)
the element \(pd\in I\) is independent of the lift of \(d\).
Form the group
\begin{equation}\label{eq:L}
  L=\prod_{r\in\F_p}F_r,\qquad
  F_r=F(a_u:u\in I,\ u\equiv r\bmod p).
\end{equation}
The affine group \(\A\) of maps \(g(u)=\alpha u+\beta\) on \(I\)
with \(\alpha\) a unit acts by renaming the letters \(a_u\).
It permutes the factors according to its reduction modulo \(p\).

Order \(X\) as \(x_1,\ldots,x_\ell\), where \(\ell\le8\). For distinct
\(u,v\in I\) in the same residue class \(r\) use the substitution
\[
          C_{u,v}(x_j)=a_u a_v^j a_u^{40} a_v^j a_u \in F_r .
\]
\begin{lemma}\label{lem:free}
Within \(F_r\), the displayed words over all ordered pairs \(u,v\)
and all \(j\) freely generate a subgroup \(D_r\) with these words as
a basis.
\end{lemma}
\begin{proof}
The first two letters determine \(u,v\), and the length of the first
\(a_v\)-run determines \(j\). Distinct words have common prefix and
common suffix of length at most nine. In a reduced product in the
proposed basis, a boundary between two adjacent factors can thus lose
at most nine letters from either side. Indeed, cancellation compares
prefixes or suffixes of distinct positive words, and equal words with
opposite signs are excluded. Until the first factor disappears only
original neighbors can interact. That first disappearance is impossible
since every factor has length at least \(44>18\).
\end{proof}

The direction \(v-u\) can therefore be read by a homomorphism on
\(D_r\) which retains only basis words with a selected difference.
Define
\begin{equation}\label{eq:W}
 W=\prod_{r\in S} C_{\bar r,\,\bar r+p(\pi(r)-r)}(v_r)\in L,
       \qquad Z=\langle g(W):g\in\A\rangle .
\end{equation}
The terms commute because they are in different factors. The coding
commutes with renaming letters, so \(Z\le\prod_r D_r\) and
\(Z\) is invariant under \(\A\).

\subsection{Reading two factors and clearing the others}

\begin{prop}\label{prop:orbit}
For every word \(w\) on \(X_0\) put \(u(w)=C_{0,p}([w,z])\in F_0\le L\).
Then
\[
               u(w)\in Z\quad\Longleftrightarrow\quad w=1\text{ in }Q_0 .
\]
\end{prop}

\begin{proof}
\emph{Reading the pair.}
Define \(\Phi:\prod_r D_r\to F(X)\times F(X)\) by using only the
two factors \(D_0,D_1\). In \(D_0\) send \(C_{u,v}(x_j)\) to \(x_j\)
in the first coordinate if \(v-u=p\), and to \(1\) otherwise.
In \(D_1\) use \(v-u=-p\) for the second coordinate. These maps
are defined on the free bases of Lemma~\ref{lem:free}, so no extension
to \(F_0,F_1\) is required.

For \(g(u)=\alpha u+\beta\), write \(g_p\) for its reduction. If the
term at \(r\) moves to residue zero, the difference in its code becomes
\(p\alpha(\pi(r)-r)\). The first coordinate retains this term precisely
when
\[
        \alpha(\pi(r)-r)=1\text{ in }\F_p
              \quad\Longleftrightarrow\quad g_p(\pi(r))=1.
\]
The second coordinate then retains its partner. Conversely any term
retained in the second coordinate has its partner in the first.
This also describes positions carrying the empty word. Hence
\(\Phi(g(W))\) is a pair from the list including \((z,z)\), its
reverse, or \((1,1)\). All lie in the subgroup of pairs with equal
images in \(Q\). Since \(\Phi(u(w))=([w,z],1)\), membership implies
\(w=1\) in \(Q_0\) by \eqref{eq:z}.

\smallskip
\noindent\emph{Lifting the pair.}
Suppose \(w=1\) in \(Q_0\). For each pair in \eqref{eq:pairs} starting
at \(r\), use the particular translate \(W^{(r)}\) of \(W\) by
\(u\mapsto u-\bar r\) in \(I\). In the actual factors \(F_0,F_1\)
its entries are
\[
                    C_{0,p}(v_r),\qquad C_{1,1-p}(v_{r+1}).
\]
The same two substitutions occur for every pair, since all were
placed at consecutive positions with no wraparound. Take a product
of pairs and inverses expressing \((w,1)\), and replace each pair
by its translate \(W^{(r)}\) with the same exponent. This gives an
element \(D\in Z\) with entries \(C_{0,p}(w),1\) in these factors.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.063cm,y=.75cm]
\foreach \y/\name in {1/{D},0/{W}}{
\draw[gray!45] (0,\y)--(178,\y);
\node[left] at (-4,\y) {\(\name\)};
}
\foreach \x/\z in {2/41,95/136,139/178}{
\draw[ink,line width=4pt] (\x,1)--(\z,1);
}
\draw[rust,line width=4pt] (44,0)--(85,0);
\foreach \y in {0,1}{
\fill[sea] (0,\y) circle(2.4pt);
\draw[sea,line width=1pt] (1,\y-.13)--(1,\y+.13);
}
\foreach \x/\z in {2/41,95/136,139/178}{
\node[ink,font=\small] at ({(\x+\z)/2},1.48) {\(\x\text{--}\z\)};
}
\node[rust,font=\small] at (64.5,-.47) {\(44\text{--}85\)};
\node[sea,font=\small] at (0,-.47) {\(0,1\)};
\end{tikzpicture}
\caption{Possible supports in \(\F_{179}\). Away from the distinguished
positions \(0,1\), the upper and lower rows are disjoint. Only the even
starting positions \(44,46,\ldots,84\) are used for translations.}
\label{fig:support}
\end{figure}

\noindent\emph{Clearing all other factors.}
The untranslated \(W\) has entries \(C_{0,p}(z),C_{1,1-p}(z)\)
and is supported elsewhere in \([44,85]\). Every translate used in
\(D\) is supported in
\[
  ( [44,85]-r )\ \cup\ \{-r,1-r\}
      \ \subseteq\ [-40,41]\ \cup\ [-84,-43].
\]
Modulo \(179\) the right side is the union of \([0,41]\), \([139,178]\)
and \([95,136]\), disjoint from \([44,85]\) (Figure~\ref{fig:support}).
Thus outside factors \(0,1\), at least one entry of \(D,W\) is
trivial. The commutator \([D,W]\) is trivial there, and also in factor
\(1\) because the entry of \(D\) there is trivial. Its entry in factor
\(0\) is exactly \(C_{0,p}([w,z])\). Hence \([D,W]=u(w)\in Z\).
\end{proof}

Only the existence of the expression for \((w,1)\) was used.
The word \(u(w)\) itself is computed by a fixed substitution, without
finding such an expression.

\section{One relation for commutation and identification}\label{sec:slices}

We now prove Proposition~\ref{prop:three}. If two copies of \(L\)
are amalgamated over \(Z\), comparing the two copies of \(u(w)\)
decides membership in \(Z\). To implement this with a single available
relator we have to force the commutations of \eqref{eq:L} at the same
time as the identifications. We use five copies. The key is an index
permutation which fixes the first copy and interchanges its two
neighbors while preserving every primary index.

\subsection{Translation, doubling and reflection}

Keep \(p=179\) and set
\[
                N=5p^2=160205,\qquad m=p(p-1)=31862 .
\]
We record the arithmetic of the index action. Both \(179\) and \(89\)
are prime by trial division through \(13\) and \(9\), respectively.
Successive squaring gives
\[
  2^{89}\equiv-1\pmod {179}
  \qquad\text{and}\qquad
  2^{178}\equiv8951=1+50\cdot179\pmod {179^2}.
\]
Indeed \(2^{16},2^{32},2^{64}\) modulo \(179^2\) are
\(1454,31451,27690\), respectively, giving \(2^{89}\equiv27565\bmod p^2\). Since \(2^2\not\equiv1\bmod p\),
the order modulo \(p\) is \(178=2\cdot89\).
The order modulo \(p^2\) is a multiple of \(178\) dividing \(178p\),
and the second computation rules out \(178\). Hence \(2\) generates
the units of \(I\). Also \(m\equiv2\bmod4\), so
\begin{equation}\label{eq:reflect}
               2^m\equiv1\pmod{p^2},\qquad 2^m\equiv-1\pmod5 .
\end{equation}

In \(B_*\) of \eqref{eq:B}, we have \(b^s=bT\) by definition,
\(b=AT\), and \(A^s=A\). Substitution and cancellation give
\[
                 T^s=T^2,\qquad [A,T^N]=1 .
\]
This is Ren's change of generators and affine action
\cite[Section~5]{Ren}, with the extra modulus \(5\).
Use the Chinese remainder identification
\[
                     \Z/N\Z= I\times\Z/5\Z .
\]
Write \(A_{u,i}=A^{T^j}\) for \(j\) corresponding to \((u,i)\).
This is well defined by periodicity. For literal words use
\(0\le j<N\). The two conjugations satisfy
\begin{equation}\label{eq:action}
            A_{u,i}^T=A_{u+1,i+1},\qquad
            A_{u,i}^s=A_{2u,2i}.
\end{equation}
The second index labels a \emph{slice}. Powers of \(T\) translate the
two coordinates independently, while \(s^m\) reflects the slices and
fixes the primary coordinate \(u\). Every primary affine map
\(u\mapsto\alpha u+\beta\) is induced by some \(s^aT^j\), since
\(2^a=\alpha\) in \(I\) is possible and \(j\) can be chosen congruent
to \(\beta\) modulo \(p^2\). Its action on the slices is a permutation
independent of \(u\).

\subsection{The third relator}

For a word on the \(a_u\), put a subscript \(i\) on the word to
indicate the substitution \(a_u\mapsto A_{u,i}\). For \(W\) use
\eqref{eq:W} with the positions in increasing order. At this point
these are substitutions on words, since the required commutations
in a slice have yet to be proved. Define
\begin{equation}\label{eq:R}
 \begin{aligned}
   \delta_i&=[A_{0,i},A_{1,i}], & R&=\delta_0 W_1 W_0^{-1},\\
   B&=B_*/\normal{R}_{B_*}, & U(w)&=u_0(w)u_1(w)^{-1}.
 \end{aligned}
\end{equation}

Each \(A_{u,i}\) is conjugate to \(A\) in the free group on \(b,s\).
Thus \(W_1,W_0\) have the same exponent sums and \(R\in[F(b,s),F(b,s)]\).

\begin{lemma}\label{lem:agree}
The substitutions define homomorphisms \(\iota_i:L\to B\)
which agree on \(Z\).
\end{lemma}

\begin{proof}
Conjugate \(R=1\) first by the identity or by \(s^m\), then by a
power of \(T\) translating by \((0,i)\). The two resulting relations are
\[
       \delta_i W_{i+1} W_i^{-1}=1,\qquad \delta_i W_{i-1} W_i^{-1}=1.
\]
Their common ends cancel to give \(W_{i+1}=W_{i-1}\).
Step two traverses the full cycle of length five, so
\[
                    W_0=W_2=W_4=W_1=W_3 .
\]
Substitution back gives \(\delta_i=1\) for every \(i\). No reordering of
the factors in \(W_i\) has been used.

For \(u,v\) of distinct residues modulo \(p\), the difference \(v-u\)
is a unit in \(I\). The affine map \(x\mapsto(v-u)x+u\) carries
\((0,1)\) to \((u,v)\). Apply the corresponding conjugation to all
\(\delta_i=1\). Since the slices are permuted, this gives
\([A_{u,i},A_{v,i}]=1\) for all \(i\), exactly the cross-factor
commutations needed for \(\iota_i\).

Finally conjugate the entire chain of equalities of the \(W_i\)
by a word inducing \(g\in\A\) on \(I\). If the accompanying permutation
is \(\sigma\), the resulting elements are
\(\iota_{\sigma(i)}(g(W))\) and are all equal. Hence the maps
agree on every generator of \(Z\).
\end{proof}

\subsection{An exact intersection}

The preceding argument forces agreement. For the reduction we must
exclude agreement on even a single extra element of \(L\).

\begin{lemma}\label{lem:exact}
Each \(\iota_i\) is injective. For \(i\ne j\) and \(x,y\in L\),
\[
             \iota_i(x)=\iota_j(y)\quad\Longleftrightarrow\quad
                              x=y\in Z .
\]
\end{lemma}

\begin{proof}
Form the iterated amalgam
\[
           J=L_0*_Z L_1*_Z L_2*_Z L_3*_Z L_4 ,
\]
where the \(L_i\) are copies of \(L\) and the copies of \(Z\) are
identified by the identity. By normal form the copies embed and
intersect pairwise in exactly \(Z\). Write \(a_{u,i}\) for the letter
\(a_u\) in \(L_i\).

Any common affine map on the primary indices and any permutation of
the slices give an automorphism of \(J\). Indeed, the common map
preserves \(Z\) and induces the same map there from each copy, so the
factor maps agree on the amalgamated subgroup. Their inverses do too.
Use the two permutations
\[
    \tau:(u,i)\mapsto(u+1,i+1),\qquad
    \sigma:(u,i)\mapsto(2u,2i).
\]
They define a right action of
\(\Delta=\pres{\tau,\sigma}{\tau^N=1,\ \tau^\sigma=\tau^2}\)
on \(J\). In the right action, applying \(\sigma^{-1}\), then
\(\tau\), then \(\sigma\) adds two to each coordinate, which verifies
the conjugation relation with our convention.

In the semidirect product \(J\rtimes\Delta\) realizing this action by
right conjugation, put \(a=a_{0,0}\). Consider
\[
                     b\longmapsto a\tau,\qquad s\longmapsto\sigma .
\]
Since \(a^\sigma=a\), we have
\[
          [a\tau,\sigma]=(a\tau)^{-1}a\tau^2=\tau .
\]
Thus \(T\) maps to \(\tau\), \(A\) to \(a\), and \(A_{u,i}\)
to \(a_{u,i}\). The two defining relators of \(B_*\) hold since
\(a^\sigma=a\) and \(\tau^N=1\). Also \(\delta_0\) maps to the identity
by \eqref{eq:L}, and the two copies of \(W\) agree because \(W\in Z\).
This gives a homomorphism \(B\to J\rtimes\Delta\).
Its composite with \(\iota_i\) is the standard inclusion of \(L_i\).
Injectivity and the forward implication follow from the normal form
in \(J\). Lemma~\ref{lem:agree} gives the converse.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:three}]
By \eqref{eq:R}, Lemma~\ref{lem:exact} and Proposition~\ref{prop:orbit},
\[
 U(w)=1\text{ in }B
 \quad\Longleftrightarrow\quad
 \iota_0(u(w))=\iota_1(u(w))
 \quad\Longleftrightarrow\quad
 u(w)\in Z
 \quad\Longleftrightarrow\quad
 w=1\text{ in }Q_0 .
\]
All index sets and substitutions are fixed and finite, so \(U(w)\)
is computable.
\end{proof}

\section{The six surgeries and the recognition problem}\label{sec:end}

\begin{proof}[Proof of Theorems~\ref{thm:family} and~\ref{thm:main}]
Use the fixed \(Q_0,N,R\) and \(U\) of Proposition~\ref{prop:three}
and the group \(K\) of \eqref{eq:path}. On input \(w\) set
\[
                         V(w)=[e,U(w)] .
\]
By Lemma~\ref{lem:path} this word is trivial in \(K\) for \(w=1\)
in \(Q_0\), and of infinite order otherwise. In particular \(K\)
has unsolvable word problem.

We spell out the six surgery classes. Take
\[
  (q_0,q_1,q_2,q_3,q_4,q_5)=(7,11,13,17,19,23),\qquad
  X=\mathop{\#}_{i=0}^{5}(S^1\times Y(q_i)).
\]
In the respective three-manifold groups use
\((h_0,h_1,h_2,h_3,h_4,h_5)=(t,b,s,c,d,e)\).
The path in Figure~\ref{fig:path} gives the product
\[
 P=[k_1,k_3ds^{-1}]\,[k_2,k_4cb^{-1}]\,
   [k_3,k_5T^N]\,[k_4,k_5 A]\,[k_5,R].
\]
For the circle generators \(y_i\), do surgery on the classes
\[
       y_0\big(V(w)Pt^{-1}\big)^{-1},\qquad
       y_i h_i t^{-1}\quad(1\le i\le5).
\]
Only the first class varies with \(w\). Proposition~\ref{prop:realization}
gives a homology sphere with Euler characteristic \(-10+12=2\)
and an algorithm returning a triangulated homology sphere \(M_w\)
with the same fundamental group \(G(V(w))\).

If \(w\ne1\) in \(Q_0\), Theorem~\ref{thm:transfer} embeds \(K\) in
\(\pih(M_w)\). If \(w=1\), that theorem gives \(\pih(M_w)=1\).
In the latter case successive applications of Hurewicz give
\(\pi_2(M_w)=\pi_3(M_w)=0\) and
\(\pi_4(M_w)\cong H_4(M_w)\cong\Z\).
A map \(S^4\to M_w\) representing a generator induces an isomorphism
on all homology groups. It is a homotopy equivalence by the homological
Whitehead theorem for simply connected CW complexes. Freedman's
topological four-dimensional Poincar\'e theorem
\cite{Freedman}, in the form of \cite[Corollary~7.1B]{FQ}, now gives
\(M_w\cong_{\rm TOP}S^4\).

The alternative is therefore exact on a computable family lying
entirely within the homology-sphere promise. A topological recognizer
for \(S^4\) would decide the word problem of \(Q_0\).
\end{proof}

\end{document}